\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Counting additions at random finite prices},
 pdfauthor={William Bergamo},
 pdfsubject={Research preprint. Not peer reviewed.},
 pdfkeywords={additive complexity, support functions, tropical circuits, weighted counting}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 010 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Counting additions at\\[1mm] random finite prices\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 21 December 2026\par}
\end{center}
\begin{abstract}
Assign a positive price to each coordinate of a binary word.
Its weight is the product of the prices at coordinates equal to one.
We study the total weight of a family of words. For each family
below, a sampler takes the word length $N$ and an integer total size
budget $B\ge N$ in unary. It uses fair bits and polynomial time to
sample integer base-two log prices. The distribution is fixed before
the circuit is chosen. We allow binary addition, multiplication and
division, arbitrary positive real constants and unrestricted sharing.
For every fixed circuit of total size at most $B$, including leaves,
and every $1\le K\le 2^{2^B}$, we bound its probability of approximating
the sum within a factor $K$. For a polynomial-time testable family,
at most $cN^{4/3}/(\log_2 N)^2$ additions give success probability at
most $\exp(-cN)$ for an absolute $c>0$. For a fixed encoding of
three-literal SAT with assignments, of length $N=5L+1$, at most
$N^{\log_{48}108-\varepsilon}$ additions give success probability at
most $\exp(-N^{\log_{48}27-\varepsilon})$ for each fixed
$\varepsilon>0$. The bounds hold at all sufficiently large lengths
of each format.
The same distributions give separate bounds without any total
size restriction. Put $d=cN$ for the first family and
$d=cN/\log_2 N$ for SAT. Depth at most $d$ or a formula with at most
$2^d$ leaves gives success probability at most $\exp(-d)$. The proof
uses a rank bound that survives erasures to control how many words can
still be recovered after successive coordinate readings.
\end{abstract}

\newcommand{\RR}{\mathbb R}
\newcommand{\bits}{\{0,1\}}
\newcommand{\lgp}{\log_2}
\newcommand{\sat}{\mathcal S}
\newcommand{\tbl}{\mathcal T}
\newcommand{\loc}{\mathcal L}
\newcommand{\sgn}{\sigma}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\section{A test chosen before the circuit}

Let $F\subseteq\bits^N$ be nonempty. Give position $i$ a price $X_i>0$.
A word pays the product of the prices at its ones. Write
\[
  Z_F(X)=\sum_{y\in F}\prod_{i:y_i=1}X_i,\qquad
  h_F(x)=\max_{y\in F}\langle x,y\rangle,\qquad X_i=2^{x_i}.
\]
Suppose a circuit can estimate $Z_F$ on one input in a hundred and
is entirely unreliable elsewhere. A lower bound proved by sending
the prices to infinity along each ray has little to say about this
circuit. Its successful inputs could occupy a short segment of each
ray. We will instead choose a finite experiment and count how many
seeds can possibly give a successful answer.

\field{Model} Each input or positive real constant is one leaf.
Every other gate has two inputs and computes a sum, product or
quotient. The output is one wire. Gates can read any earlier wire
any number of times, including twice in the same operation. Size
includes leaves. Write $A$ for the number of addition gates. Depth
counts operations on a longest path. For a formula we count leaves.
A bound for formulas with at most $s$ leaves includes formulas of
total size at most $s$.

Given $B\ge N$ and a real $1\le K\le 2^{2^B}$, success means
\begin{equation}\label{eq:success}
              Z_F(X)/K\le f(X)\le K Z_F(X).
\end{equation}
The integer $B$ sets the scale of the experiment. Only the assertions
involving an addition budget at random prices require a size bound.
Constants have unlimited precision throughout.

\begin{theorem}[Finite prices]\label{th:main}
There is an absolute $c>0$ and, for each family, a single sampler
on unary $N,B$ with polynomially many fair bits and the resource
bounds of Section~\ref{sec:uniform}. It outputs integers $x_i$ with
$|x_i|\le 2^{1024N^2B+1}$. At all sufficiently large indicated lengths,
for every integer $B\ge N$, the law is fixed before the circuit is
chosen. The following bounds hold for every fixed circuit meeting
the stated resource condition and every real $1\le K\le 2^{2^B}$.
Only the addition bounds require total size at most $B$.
\begin{enumerate}
\item The family $\tbl_N$ has the fixed membership test and reduction
from three-literal SAT in Section~\ref{sec:table}.
For a circuit of total size at most $B$,
\[
 A\le cN^{4/3}/\lgp^2 N\quad\Longrightarrow\quad
 \Pr[\text{success}]\le e^{-cN}.
\]
The same probability bound holds for depth at most $cN$ or for a
formula with at most $2^{cN}$ leaves.
\item Let $\sat_L$ be the flagged SAT family of Study~008, with
$N=5L+1$. Put
\[
 \alpha=\frac{\log 108}{\log 48},\qquad \beta=\frac{\log 27}{\log 48}.
\]
For each $\eps>0$, for a circuit of size at most $B$,
\[
 A\le N^{\alpha-\eps}\quad\Longrightarrow\quad
 \Pr[\text{success}]\le\exp(-N^{\beta-\eps}).
\]
On the very same distribution, the probability is at most
$e^{-cN/\lgp N}$ for depth at most $cN/\lgp N$ or for a formula
with at most $2^{cN/\lgp N}$ leaves.
\item The local family $\loc_N$ is specified by a linear number of
bounded-width clauses, with a bounded number of occurrences of each
variable. It has the depth, formula and success bounds of part~1.
\end{enumerate}
\end{theorem}

The resource estimates give polynomial time on unary inputs. The
table extension problem is NP-complete. For SAT, $N=5L+1$ and
the choice of $\eps$ changes
the length threshold and leaves the sampler unchanged. In each part
the success set may depend on the circuit. The conclusion applies
even at factor two. It concerns a distribution of \emph{logarithms}.
Writing the prices themselves in binary can take much longer.

\begin{theorem}[All prices and exact support]\label{th:all}
For $\tbl_N$ and $\sat_L$ the two respective addition thresholds in
Theorem~\ref{th:main} are strict lower bounds on the number of additions
necessary for~\eqref{eq:success} at every positive $X$, for any fixed
finite factor $K\ge1$. There is no total size bound here.
The same strict lower bounds hold on the number of binary maxima
and minima needed to compute $h_F$ on $\RR^N$, allowing arbitrary
real linear operations and constants free of charge.
\end{theorem}

For the arithmetic assertion choose $B$ after seeing the circuit and
the factor. The error probability is positive. We prove the comparison
assertion separately in Section~\ref{sec:lex}. It allows real slopes,
so the integer separation used in the finite experiment is unavailable.

\field{Relation to previous bounds} Study~008~\cite{eight} gave
all-price bounds with $\lgp^3 N$ in the denominator on its table
family and exponent $\log_{100}256$ up to a loss on flagged SAT.
The auxiliary part of our table has changed. The SAT language is
identical. Study~009~\cite{nine} restricted prices by specifying the
fraction of the sum contributed by its largest term. Here we permit
failure on any set of the circuit's choosing and bound its remaining
probability of success. The SAT experiment samples prices. It imposes no uniform law
on the formulas or assignments encoded by the words. In particular this
says nothing about average-case decision SAT under random clauses.

\section{From arithmetic to a finite list of slopes}\label{sec:compile}

Use $p$ for a variable log price. Replace a constant $a$ by $\lgp a$,
a variable by $p_i$, a product by a sum, a quotient by a difference,
and an addition by a maximum. Choose the second branch on equality
throughout an evaluation. At each point every wire now selects an
affine form, including its constant term. Different points may select
different forms. The value of the selected form at the point equals
the value of the transformed wire.

\begin{lemma}\label{lem:lines}
After $n$ gates including leaves, each wire in the transformed
computation has integral slope. Its value and each selected affine
form, extended to the full input space, are $2^n$-Lipschitz in the
supremum norm. The value differs from the base-two logarithm of the
original wire by at most $2^n$. If $k$ additions have occurred, at
most $2^k$ forms are selected by each wire.
\end{lemma}
\begin{proof}
A leaf has error zero. Sums and differences add the two error
bounds. In the remaining case use
\[
  0\le \lgp(a+b)-\max(\lgp a,\lgp b)\le1.
\]
The maximum propagates the larger error. Both recurrences fit $2^n$,
including the case of using a wire twice. The Lipschitz bound follows
from the same induction without the unit error. For error and
Lipschitz bounds the same induction works with depth in place
of gate count, taking leaves at depth zero. Each complete string
of branch decisions determines one affine circuit and hence one
form at every wire.
\end{proof}

Since $h_F(p)\le\lgp Z_F(2^p)\le h_F(p)+\lgp|F|$, success implies
\begin{equation}\label{eq:E}
  |a(p)-h_F(p)|\le 2^n+\lgp K+\lgp |F|=:E_0
\end{equation}
for the selected output $a$. The estimate allows arbitrary quotients
and reuse. No expansion into a numerator and denominator is needed.

\subsection{The list of corrections}

Write a maximum of $a,b$ as $a+\max(0,b-a)$. For each such gate
retain the pair $(u,z)$ of selected forms for the input difference
and for the correction. Pointwise $z$ is either zero or $u$. After
projection to the slopes on any $m$ specified coordinates this
identity still holds. Each $u$ is a fixed vector plus a linear
combination of earlier $z$'s. The same description holds for the
output using the entire ordered list.

Let $S$ be any set of outcomes. A gate is \emph{live} on $S$ if
neither $z=0$ nor $z=u$ holds throughout $S$. This definition uses
the actual projected vectors. In particular a tie at which both
vectors vanish cannot by itself make a gate live. Write $a(S)$ for
the live count, with multiplicity of gates. A gate that ceases to be
live stays so on every subset. A list is \emph{stable in $K_0$} on
$S$, for a linear subspace $K_0\subseteq\RR^m$, if
\[
                    z(s)-z(t)\in K_0
               \quad(s,t\in S)
\]
for each gate. Every wire then has its differences in $K_0$.
The number of possible output vectors on $S$ is at most $2^{a(S)}$.
Indeed a nonlive gate can be replaced on $S$ by one fixed branch.
The remaining branch bits determine the entire evaluation on $S$.

\section{What can remain after a coordinate is read?}\label{sec:rank}

Fix a real subspace $K_0\subseteq\RR^m$ and positive integers
$h,\ell,g,R$ with $h\le m$ and $\ell R\le g$. We use two hypotheses.
\begin{description}
\item[Distance.] Every nonzero vector of $K_0$ has at least $h$
nonzero coordinates.
\item[Intersection.] For every matrix $D$ with $m$ columns and
at most $2g$ rows, if at most $h$ columns have more than $2\ell$
nonzero entries, then
\[
                 \dim(K_0\cap\operatorname{row}D)<R.
\]
There is no restriction on the entries in the exceptional columns.
\end{description}
Suppose the list is stable in $K_0$ on $S$. To read $i$ we may
pass to \emph{any} subset on which the $i$th component of every
correction is constant. The subset may be empty. Neither the constants
nor the number of surviving outcomes enter the next lemma.

\begin{lemma}[Rank accounting]\label{lem:debit}
A state with a list of $k$ gates admits an initial integer budget
$k$. Budgets persist on subsets. Whenever at least $g$ gates are live,
there are at least $h$ coordinates such that every allowed reading
decreases the available budget by at least $\ell$.
\end{lemma}
\begin{proof}
A certificate for budget $b$ consists of a cut into a prefix $P$ and
a suffix $Q$, and a subspace $W\subseteq K_0$ in which the prefix
is stable, such that
\[
                  a_Q(S)+\ell\dim W\le b .
\]
The empty prefix suffices initially. If $W\ne0$, choose a nonzero
$v\in W$. At each position of its support replace $W$ after the
reading by $W\cap\{x:x_i=0\}$. This decreases the dimension by one, and
the live count cannot increase.

When $W=0$, all prefix corrections are constant on $S$. Induction
in the list then fixes every prefix input difference. A constant
correction is zero or always the difference, so the prefix has no
live gates. We may start again with the full live count as budget.

Take the shortest prefix $P'$ containing $g$ live gates. Call $i$
cheap if some nonempty reading on this prefix removes fewer than
$\ell$ of those gates. If at least $h$ positions are not cheap we
can decrease the live count directly. Otherwise choose for each
cheap $i$ an outcome $s_i$ in a witnessing reading. At the remaining
positions take any outcome in $S$. For a vector-valued wire $v$ put
$\widehat v_i=v(s_i)_i$. Collect $\widehat u$ and $\widehat z$
for each live gate of $P'$ in a matrix of $2g$ rows.
For a gate still live after the witnessing reading, both $u_i$ and
$z_i$ are fixed on that reading. The two branches both occur, so
these two fixed entries must be zero. Thus a cheap column has fewer
than $2\ell$ nonzeros.

Let $D$ be this matrix. For all $s\in S$, each prefix wire
$v(s)-\widehat v$ belongs to its row span. Indeed the assertion
passes through affine combinations. At an inactive gate use its
fixed branch. At a live gate the row span already contains
$\widehat u$ and $\widehat z$, and the new vector is either zero
or $u(s)$. Taking differences between outcomes proves stability
in $W'=K_0\cap\operatorname{row}D$. This space is nonzero, since
the prefix has live gates, and $\ell\dim W'\le g$. We can therefore
pay for the new prefix and apply the first case to $W'$.
\end{proof}

The separate choice of $s_i$ for each column is important. Requiring
one outcome to witness cheapness at all coordinates would change
the hypothesis of the lemma.

\begin{lemma}[Counting paths]\label{lem:paths}
Choose $d$ independent uniform coordinates with replacement. Starting
with any stable set, suppose each successive state is determined by
the prefix of chosen coordinates and obeys the reading rule. The
fraction of paths ending with at least $g$ live gates is at most
\begin{equation}\label{eq:path}
      2^{\lfloor k/\ell\rfloor}(1-h/(2m))^d .
\end{equation}
\end{lemma}
\begin{proof}
Give a state of budget $b$ weight $2^{\lfloor b/\ell\rfloor}$ if it
has at least $g$ live gates, and zero otherwise. The zero case is
permanent. At least $h$ children have at most half the parent's weight
and the others have at most its weight. Iteration and the unit lower
bound at a surviving leaf give~\eqref{eq:path}.
\end{proof}

\subsection{Depth uses distance alone}\label{sec:depth}
For this argument record every internal wire's selected slope.
Unroll sharing into a binary tree. Stability and readings now apply
to the recorded slopes. Put $b_v(S)=1$ when the slope at node $v$
varies on $S$, and zero otherwise. For any child sets $S_i$ obtained
by readings and a node with children $a,b$,
\begin{equation}\label{eq:bit}
  \sum_i b_v(S_i)\le m b_v(S)
             -h\big(b_v(S)-b_a(S)-b_b(S)\big).
\end{equation}
The only case needing proof is a varying node with two fixed children.
There are then just two possible slopes. Their nonzero difference
lies in $K_0$. Every coordinate in its support separates them.

Define $W_v=0$ at leaves and $W_v=b_v+2(W_a+W_b)$ otherwise.
At height $n$, $b_v\le W_v\le 8^n$. Adding~\eqref{eq:bit} to twice
the inductive bounds gives
\[
 \sum_i W_v(S_i)\le mW_v(S)-\tfrac h2(W_v(S)+b_v(S)).
\]
Consequently the fraction of paths on which the output varies is at
most $2^{3n}(1-h/(2m))^d$. At all other leaves just one output
slope is possible.

\field{How many forms at one node?} Depth $n$ permits up to $2^n$
internal nodes. Counting all their branch patterns would be too
expensive. Instead write each selected form as a difference of two
selected upper envelopes. At a leaf take zero as the second envelope.
Sums add corresponding envelopes and differences swap the second
pair before addition. At a maximum use
\[
 \max(a-b,c-d)=\max(a+d,c+b)-(b+d).
\]
Choose the same branch on equality in the two descriptions.
Each envelope selects a global minorant attaining equality at the
point. Two selected minorants of the same slope have the same
intercept, by evaluating at their points of contact. The integral
coordinates of these slopes have absolute value at most $2^n$.
Thus $(2^{n+1}+1)^{2N}$ pairs suffice. We will use the common cap
$2^{(n+2)(2N+1)}$ for both the number of nodes and the number of
forms at each node.

\field{Formula size} A formula with $s$ leaves has logarithmic error
at most $s$ after the transformation of Section~\ref{sec:compile},
by adding the two leaf counts at each step. Push signs to the leaves,
interchanging maxima and minima when necessary. We balance this
exact piecewise-linear expression, keeping the error estimate from
the original formula. The decomposition is a variant of the
classical expression-balancing argument~\cite{brent}.

A one-hole context with $b$ leaves outside its hole has form
\[
                \max(\min(x+a,u),v),
\]
where each of the shift and the two limits may be absent and each
present expression has at most $b$ leaves. To see the induction, an
outer sum adds the new sibling to each present parameter and starts
a missing shift. An outer minimum takes the minimum with each
present limit and supplies a missing upper limit. An outer maximum
updates the lower limit. These operations cover even a reversed
pair of limits, where the output is constant in $x$.

Set $t_0=1$, $t_{j+1}=t_j+\lceil t_j/2\rceil$.
If there are more than $t_j$ and at most $t_{j+1}$ leaves, take a
minimal subtree with more than $\lfloor(t_j-1)/2\rfloor$ leaves.
Its size is between $\lceil t_j/2\rceil$ and $t_j$, so at most
$t_j$ leaves lie outside it. Compute the subtree and each context
parameter recursively in parallel. The final shift, minimum and
maximum cost at most five further levels, since negating both inputs
and the output implements a minimum with one maximum. As
$t_{2p}\ge2^p$, depth $10p$ suffices for $s\le2^p$. The rebalanced
tree has the same value and we use its own selected slopes throughout.

\section{How to make a coordinate reading with finite prices}\label{sec:finite}

Let the first $m$ positions be primary, after reindexing. A hidden word
$y\in\bits^m$ has a report $c(y)$ taking at most $2^b$ values. A matrix
$H$ of integer checks on these positions satisfies
\[
                    c(y)=c(y')\ \Longrightarrow\ Hy=Hy'.
\]
We pin a pattern determined by $c(y)$ on distinct auxiliary
positions disjoint from the primary positions. We require two facts. First, some word in $F$
has these pins and primary word $y$. Second, every word satisfying
the pins has primary check vector $Hy$. There may be many completions.
Put $K_0=\ker H$ over the reals. All primary directions below are
extended by zero on the other positions.

\subsection{The experiment}
Write $P=(B+2)(2N+1)$, $T=2^{8(P+1)}$ and set
\[
 U_j=8T(4T)^{d-j}\quad(0\le j\le d),\qquad
 L_j=T U_{j+1}\quad(0\le j<d).
\]
Write $[q]=\{0,\ldots,q-1\}$. Draw independently a uniform $y$,
a uniform sequence $i_0,\ldots,i_{d-1}$ of primary positions, an
integer $b_s\in[TU_0]$ for each check row, $e_j\in[L_j]$ for each
step and $w_i\in[T]$ for each primary position. All the indicated
integer draws are uniform. With $\sigma_i=2y_i-1$ and $e^{(i)}$
the $i$th unit vector, the unpinned part is
\begin{equation}\label{eq:draw}
 H^\top b+\sum_{j<d}(L_j+e_j)\sigma_{i_j}e^{(i_j)}
              +4T\sigma+w .
\end{equation}
A pinned bit $v$ contributes $(2v-1)D$ at its position.
For $q$ check rows of entry magnitude at most $H_*$ take
\[
   \rho=U_0+qTU_0H_*,\qquad D=2N\rho+1 .
\]
Each coordinate of~\eqref{eq:draw} is bounded in absolute value
by $\rho$. A word missing even one pin loses more than the maximum
possible change in its remaining score. Among words meeting the pins
the first term has a common score. Every other term favors $y$, and
the last two together favor it strictly in each differing position.
In particular a fixed completion of $y$ attains the maximum for
\emph{all} values of $w$.

There is also a geometric use of the scales. Take as initial center
the pin prices plus $H^\top b$. After step $j$ add the corresponding
summand of~\eqref{eq:draw} to the center. The final point is within
$U_0$ of the initial center and within $U_{j+1}$ of each new center.
Indeed the last perturbation has norm at most $5T$, and
$2TU_{j+1}+U_{j+1}\le U_j$. All these distances use the supremum norm.

\subsection{A counting estimate with arbitrary intercepts}
A center $p$ with radius $s$ is clean for directions $D_1,\ldots,D_q$
if at every recorded wire the slopes selected anywhere in the box
have the same inner products with the directions as the slope at $p$.
We use the correction wires for addition counting, and every internal
wire for depth.

\begin{lemma}\label{lem:clean}
Suppose there are at most $2^P$ recorded wires and at most $2^P$
forms per wire. Their integral slopes and their values satisfy the
Lipschitz bounds of Lemma~\ref{lem:lines} with exponent at most $P$.
Start at any fixed point, add independent uniform integer multiples
from $[Ts]$ of integral directions, and take the resulting point as
center. For integral $s\ge1$ the probability of a failure of cleanliness
is at most
\[
                \lambda=2^{3P}(2\cdot2^{P+1}+1)/T .
\]
\end{lemma}
\begin{proof}
If form $a$ is selected in the box and form $a'$ at the center,
their values at the center differ by at most $2^{P+1}s$. This uses
one Lipschitz bound for the extended form and one for the wire.
If their slopes disagree along a listed direction, freeze all
coefficients except that direction's. The affine difference now
has a nonzero integer step. At most $2\cdot2^{P+1}s+1$ integers
can keep it in range. Sum over ordered pairs and wires. One direction
witnessing disagreement per pair suffices, even if the rows are
linearly dependent.
\end{proof}

Apply the lemma first to the rows of $H$, then at each new center
to the signed unit direction just used. The lower endpoint $L_j$ of
the amplitude is part of the fixed starting point. Each estimate
holds with the earlier random choices fixed. The sum of failure
probabilities is at most $(d+1)\lambda$.

Now freeze everything except $w$. If the selected output slope on
the primary positions differs from $y$, the difference between
the output form and the winning word has a nonzero integer step in
some $w_i$. By~\eqref{eq:E} and the same interval count, success
with an incorrect projected slope has probability at most
\begin{equation}\label{eq:last}
                     2^P(2\cdot2^{P+2}+1)/T .
\end{equation}
Here $E_0\le 2^{P+2}$ follows from $|F|\le2^N$ and the tolerance
bound. For a shared circuit there are at most $B$ additions and
$2^B$ possible forms per recorded correction. Their Lipschitz bounds
follow by applying the maximum operation to $0,b-a$ in the same
gate step. For depth we use Section~\ref{sec:depth} with $n\le B$.

\subsection{Two orders of counting}
Hold $b_s,e_j,w_i$ fixed. For a particular report and prefix of signs
and positions take the intersection of all the boxes specified so
far. Declare it empty if any specified center is unclean. At the root
this set is stable in $\ker H$. At a step it is a subset of the
preceding set on which every recorded slope is fixed at the new
coordinate. Every clean successful outcome outside the error
in~\eqref{eq:last} lies in its own final cell and recovers $y$.

For a fixed $y$ the signs are determined by the positions as they
arrive. Lemma~\ref{lem:paths} bounds the fraction of paths ending with
at least $g$ live gates. In the other direction, for fixed positions
there are at most $2^{b+d}$ labels, consisting of the report and the
$d$ signs. Each remaining cell can recover at most $2^g$ distinct
words. This gives
\begin{align}
 \Pr[\text{success}]
 &\le (d+1)\lambda+2^P(2\cdot2^{P+2}+1)/T \nonumber\\
 &\quad +2^{b+d+g-m}
             +2^{\lfloor A/\ell\rfloor}(1-h/(2m))^d .\label{eq:sum}
\end{align}
For depth $n$ use $g=0$ in the third term and $3n$ in place of
$\lfloor A/\ell\rfloor$ in the fourth. In this case the division
into cells uses constancy of the output slope. Counting in the two
orders avoids any assumption that positions conditioned on a
successful answer remain uniform.

\begin{proposition}[A common finite test]\label{prop:test}
Take $B\ge N$ and $1\le K\le 2^{2^B}$ as in Section~1.
Assume the distance and intersection conditions, and suppose
\begin{equation}\label{eq:room}
 b+d+g+p\le m,\qquad 10p\le m,\qquad
                   2m(p+30p)\le dh .
\end{equation}
For $r\le p$ and $d\le B$, the success probability is at most
$4\cdot2^{-r}$ under any of the bounds
\[
  \text{size }\le B,\ A\le\ell p
  \qquad\text{or}\qquad
  \text{depth }\le10p
  \qquad\text{or}\qquad
  \text{formula leaves }\le2^p .
\]
For the last two resources alone, omit the intersection hypothesis
and take $g=0$ in~\eqref{eq:room}.
\end{proposition}
\begin{proof}
Each of the first two terms in~\eqref{eq:sum} is at most $2^{-r}$
by $d,r\le P$ and the definition of $T$. The third follows from
the first inequality in~\eqref{eq:room}. For the fourth use
$(1-h/(2m))^d\le\exp(-dh/(2m))\le2^{-31p}$.
\end{proof}

If an independent random header selects checks for which the
hypotheses can fail with probability at most $2\cdot2^{-r}$, charge
all such headers as successful. The total is at most $6\cdot2^{-r}$.
The family itself will be fixed before drawing this header.

\section{Small groups and erased columns}\label{sec:repair}

A group check sums the bits at a set of at most $16384$ positions.
Its report uses fifteen bits, including the case in which every bit
is one. A group isolates $i$ in $E$ if its intersection with $E$ is
exactly $\{i\}$. We need the following numerical incidence property.
\begin{lemma}\label{lem:groups}
For $i\ge0$ put $m=2^{84i+15120}$ and $h=m/2^{134}$. There is one
construction of $30m/2048$ group checks. Each position occurs in at
most $160$ groups. In every nonempty $E$ of at most $h$ positions,
some position is isolated in at least $100$ groups.
\end{lemma}

We give the construction below. Its first consequence is distance.
A nonzero vector supported on $E$ cannot sum to zero in a group
isolating a position of its support. The following stronger consequence
is the reason for insisting on many isolations.

\begin{lemma}[Repair]\label{lem:repair}
Suppose $U$ is contained both in the kernel of the group checks and
in the span of $s$ rows with at most $h$ exceptional columns. If the
other columns have at most $2\ell$ nonzeros each, then $U$ lies in
the span of $s$ rows with at most $5m(2\ell)$ nonzeros in total.
\end{lemma}
\begin{proof}
Erase the exceptional columns, setting them to zero. Retain the
coefficients that represented each vector of $U$. They still work
on every unerased column. For a group $G$ define its charge as the
sum of the current nonzero counts in its columns. Let $D$ be the
total nonzero count. Use the potential
\[
             40D+\sum_{G:G\cap E\ne\varnothing}\text{charge}(G),
\]
where $E$ is the remaining erased set. Initially the potential is
at most $200m(2\ell)$. Choose the position supplied by
Lemma~\ref{lem:groups}, then a least-charge group isolating it.
If this charge is $v$, fill the column with the negative sum of the
other columns of the group. The old coefficients work there too,
because all vectors of $U$ solve the check. The new column has at
most $v$ nonzeros. At least $100$ groups leave the sum, each of
charge at least $v$. At most $60$ remaining groups can gain $v$.
The potential therefore never increases. At the end divide by $40$.
\end{proof}

\subsection{Two walks from constant tables}\label{sec:walk}

Represent a regular directed walk by a permutation of vertex and port
pairs. The step operator averages over the incoming choice of a
uniform port and reads the new vertex. It preserves uniform measure.
Write $\lambda$ for an upper bound on its norm on mean-zero real
functions in the uniform $L^2$ norm. Independent successive ports
multiply the bounds. We use the zig-zag construction of Reingold,
Vadhan and Wigderson~\cite{rvw} in two sizes.

On the binary cube of dimension $a$ take a table of $D$ shifts with
all nontrivial character averages of absolute value at most $1/100$.
Such a table exists for $D>20000(a+1)$. For a fixed character a
uniform shift gives a random sign. Its exponential moment is
$\cosh t\le e^{t^2/2}$. The two tails, evaluated at $t=1/100$ and
summed over the $2^a-1$ nonconstant characters, have total probability
less than one. Character orthogonality gives the norm bound. This
finite search is used only at $(a,D)=(84,2^{21})$ and $(184,2^{23})$.

The large step in a zig-zag product permutes the vertex and its port.
Before and after it apply a small step on the port. If the large
step has bound $1/16$ and the small one $1/100$, the new bound is
at most $1/4$. For a unit mean-zero function, split off its fiber
mean. The first small step leaves a residual of norm at most $1/100$.
After the permutation the new fiber mean has norm at most
$1/16+1/100$. The final small step leaves a residual of norm at most
$1/100$. These estimates suffice.

Start at a single vertex of degree $2^{42}$ with loops. Square the
walk and zig-zag with the $84$-bit table, identifying the two ports
with $84$ bits. Each round restores the degree and multiplies the
number of vertices by $2^{84}$. After $i$ rounds take $40$ steps.
The resulting walk has degree $2^{1680}$ and norm at most $2^{-80}$.

A second version starts at degree $2^{46}$. At each round tensor
two copies of the squared walk before the zig-zag step with the
$184$-bit table. A tensor product preserves the bound on the
mean-zero space, by splitting into constants and their orthogonal
complements in each factor. The vertex length obeys
$w_0=0$, $w_{j+1}=2w_j+184$. For $s$ desired bits take
$j=\lfloor\lgp(s+1)\rfloor+1$. Then
$s\le w_j\le368(s+1)$. Again take $40$ steps. The norm is at most
$2^{-80}$ and a port costs $1840$ bits. A uniform vertex supplies
$s$ independent bits. The successive vertices along a path will
be dependent.

\subsection{Ten layers of local checks}
\begin{proof}[Proof of Lemma~\ref{lem:groups}]
Use as positions all paths of nine steps of the first walk, including
the starting vertex and the nine ports. At each of the ten times
the path can equally be indexed by the current vertex and a string
of nine ports, since each step permutes vertex and port. Each fiber
has size $\Delta=2^{15120}$.

First fix one table for a fiber. Assign sixteen labeled copies of
each point independently to $q_0=\Delta/2048$ bins. For a set of
$s$ points, the event of occupying at most $14s$ bins somewhere
has union bound
\[
 \binom{\Delta}{s}\binom{q_0}{14s}
           (14s/q_0)^{16s}\le4^{-s}
       \qquad(1\le s\le\Delta/2^{62}).
\]
Indeed $\binom ab b^b\le(4a)^b$ and
$2^{40}\Delta s\le q_0^2$. The sum is below one. Split bins into
pieces of capacity $16384$ and pad to $3q_0$ bins. This cannot
decrease the number of occupied bins. Forget multiplicities inside
each bin. More than $14s$ occupied bins with at most $16s$ incidences
give at least $12s$ isolations. Use the same table in every fiber.

For a set $E$ of density $\delta\le2^{-134}$ call a vertex heavy at
a time if its fiber contains more than $\Delta/2^{62}$ members of
$E$. The heavy vertices at that time have density at most $2^{62}\delta$.
For any two distinct times, the fraction of all paths visiting both
heavy sets is at most
\[
        (2^{62}\delta)^2+2^{-80}2^{62}\delta\le\delta/500 .
\]
This follows by subtracting the means from the indicators, applying
the intervening step operator and using Cauchy--Schwarz. Within $E$
the total number of heavy visits is at most
$(1+90/500)|E|\le6|E|/5$. Count the first visit once per path and
charge all additional visits to ordered pairs. The remaining light
fibers give at least $12(10-6/5)|E|>100|E|$ isolations. The
ten layers give load at most $160$ and the asserted group count.
\end{proof}

\subsection{The local language}
At length $N$ take the largest $i$ with $4096m\le N$ in
Lemma~\ref{lem:groups}. For lengths lacking such an $i$ take just the
zero word. Use $m$ primary bits, the fifteen-bit group reports and
arbitrary remaining bits. This defines $\loc_N$. For each group
forbid every assignment on its input and report bits that gives
a wrong sum. One forbidden pattern gives a clause of width at most
$16399$. There are at most $N2^{16399}$ clauses in total and
$160\cdot2^{16399}$ occurrences per variable. These constants are
large even for a theoretical construction.

Use $d=m/8$, $p=r=h/1024$ and pin the report. There are
$450m/2048$ report bits. Thus~\eqref{eq:room} holds with $g=0$.
Moreover $N<2^{96}m$ and $N\le2^{243}r$. Proposition~\ref{prop:test}
gives the claimed depth and formula rates, subject to the conversion
to fair bits in Section~\ref{sec:uniform}.

\section{Overlapping lists with a short random description}\label{sec:lists}

The group checks let us work with total sparsity. We now arrange for
a subspace of interest to have substantial rank on many short lists.
For a list $P_j$ of $t$ positions, write $P_j W$ for the image of
$W$ under restriction in list order, retaining repetitions.

\begin{lemma}[Lists]\label{lem:lists}
For $m,q,t,R>0$ use $D$ marks per position from $b_0=2^a$ labels. Assume
\[
 b_0+\lfloor mD/t\rfloor\le q\le 2b_0,\qquad qt\le em .
\]
Let $p_0$ be a power of two and $Y,z$ positive integers satisfying
\begin{align*}
 1024p_0&\le D,& 2^{160}R&\le16^{p_0},&
 m&\le 2^{140}z,\\
 7b_0R^2+r&\le z,&4z&\le YR,&YR&<h.
\end{align*}
Using at most $368(Da+1)+1840m$ random bits we can produce lists
of load at most $e+D$. Except with probability $2^{-r}$, for every
subspace of distance at least $h$ and dimension at least $R$, there
is an $R$-dimensional subspace $W$ of it for which
\begin{equation}\label{eq:wide}
                         qR\le64\sum_{j=1}^q \dim P_j W .
\end{equation}
\end{lemma}

\subsection{A normalization of coordinates}
Start with any such $W$ of dimension $R$. The coordinate functionals
on $W$ contain $Y$ disjoint bases. After deleting fewer than $h$
coordinates the others still span the dual, since a nonzero vector
in their common kernel would have support smaller than $h$. Extract
one basis at a time.

Identify the dual with $\RR^R$. We need an invertible linear
map $T_0$ such that the $YR$ chosen vectors, after transformation and
normalization to unit vectors $x_i$, satisfy
\begin{equation}\label{eq:radial}
        \sum_i\langle u,x_i\rangle^2\le4Y\qquad(\|u\|=1).
\end{equation}
This is a coarse radial isotropic position estimate, related to
the basis-polytope method discussed by Hardt and Moitra~\cite{hm}.
Here is a short proof for this special case. For each basis $B$ use
the score
\[
 \log|\det T_0|-\sum_{v\in B}\log\|T_0v\|.
\]
Hadamard's inequality bounds the score above by $-\log|\det B|$.
Choose a common transform whose total score is within $Y/2$ of the
supremum. Postcompose with the map halving the component along $u$.
The determinant contribution loses $\log 2$ per basis, and the gain
for a normalized vector $x$ is
$-\tfrac12\log(1-\tfrac34\langle u,x\rangle^2)
\ge\tfrac38\langle u,x\rangle^2$. A violation of~\eqref{eq:radial}
would increase the score by more than $Y/2$, a contradiction.
This transform is used only in the proof.

\subsection{A simultaneous test for all projections}
For each label $j$ consider a symmetric contraction $Q_j$ on $\RR^R$.
Call a tuple $(a_1,\ldots,a_D)$ bad if there is a unit vector $v$
such that
\[
    Q_{a_i}v=v\ \text{for all }i,\qquad
    b_0^{-1}\sum_j\langle Q_jv,v\rangle\le1/4 .
\]
Take an operator norm $1/32$-net of symmetric contractions with
centers in that set. Disjoint balls of radius $1/64$ inside the
ball of radius $65/64$ give at most $65^{R^2}$ centers, using volume
in the ambient operator space. For the nearest tuple of centers
$C_j$, let $Z_j=C_j-b_0^{-1}\sum_s C_s$. A bad tuple then satisfies
\[
          \Big\langle \sum_{i=1}^D Z_{a_i}v,v\Big\rangle\ge D/2 .
\]
For independent uniform labels the probability of this last event
is at most $R/16^{p_0}$. Indeed expand the expected trace of the
$2p_0$-th power. In any ordered product with a position occurring
exactly once, averaging that position gives zero. At most
$\binom D{p_0}p_0^{2p_0}$ products remain. Each trace is bounded in
magnitude by $R2^{2p_0}$. The event forces the nonnegative trace
to be at least $(D/2)^{2p_0}$. The claimed bound follows from
$\binom D{p_0}p_0^{p_0}\le(4D)^{p_0}$ and $D\ge1024p_0$.
This argument keeps the order of the factors throughout.

Use the second walk of Section~\ref{sec:walk} with $s=Da$ bits.
Read the first $m$ vertices of a path of $m$ steps starting at a
uniform vertex. At each vertex the $D$ labels are jointly uniform.
For one net test the violating vertices have density at most $2^{-160}$.
For completeness, write $M$ for the step operator, $A$ for these
vertices and $w=1+\1_A$. For uniform $L^2$ norm,
\[
 \|wMf\|_2^2\le \|Mf\|_2^2+
       6\|Mf-\E f\|_2^2+6(\E f)^2\Pr(A)
           \le (1+2^{-150})\|f\|_2^2 .
\]
If $V$ counts visits, iteration from the constant function gives
$\E 2^V\le(1+2^{-150})^{m/2}\le2^z$. Thus $V\ge2z$ has probability
at most $2^{-z}$. Union over the $65^{b_0R^2}$ net tests. Except
with probability $2^{-r}$, at most $YR/2$ tuples are bad for
\emph{any} choice of the original contractions. This application
uses a scalar walk estimate after the net argument. General matrix
concentration along expander walks is studied in~\cite{glss}.

\subsection{From marks to lists}
\begin{proof}[Conclusion of Lemma~\ref{lem:lists}]
For each label sort all occurrences by the index of the position
and the mark, and split into consecutive chunks of at most $t$.
Reserve $\lfloor n/t\rfloor+1$ chunks for a label occurring $n$
times. The room inequality suffices. Deduplicate positions in each
chunk. Add empty chunks as needed. Fill unused slots by embedding
the entire $q\times t$ rectangle into $e$ copies of the positions
in ordinary product order and using the position associated with
the slot. Each position occurs at most $e+D$ times.

Let $V_j$ be the sum of the dual spans of the lists carrying label
$j$. Apply $T_0$ to these spaces and take their orthogonal projections
as $Q_j$. A marked coordinate lies in each corresponding space.
Of the $YR$ normalized vectors, at least half therefore have mean
squared projection greater than $1/4$. On the other hand, summing
\eqref{eq:radial} over an orthonormal basis of a space bounds its
total squared projection by $4Y$ times its dimension. Hence
\[
 b_0YR/8\le4Y\sum_j\dim V_j
             \le4Y\sum_s\dim P_s W.
\]
Use $q\le2b_0$ to finish. Both the choice of bases and the choice
of spaces may depend on the sampled path.
\end{proof}

\section{Checks on each list}\label{sec:short}

Use $f$ blocks and $a_0$ output rows per block. In this section $k$
is a local rank threshold. Each list has $t$ entries. Put
$Q=2kfa_0$ and let $u$ be a budget on the total number of nonzeros.
We require
\begin{gather}
 t\ge17,\quad 1\le k\le t,\quad 4t\le fk,\quad fa_0\le t,\quad
 a_0\ge1,\quad 1\le g, \nonumber\\
 128(2g)\le fa_0,\qquad 128u\le fa_0 k,\qquad
                   2^r q\le t^{29Q}. \label{eq:short}
\end{gather}
In particular the sparsity assumption below is a single total
budget. The repair in Lemma~\ref{lem:repair} could have put many
entries in a few columns.

\begin{lemma}\label{lem:local}
There are $fa_0$ integer checks on each list with the following
property except with probability at most $2^{-r}$ over their common
random table. For each list, every subspace in the kernel of its
checks contained in the span of $2g$ rows with at most $u$ nonzeros
altogether has dimension less than $k$. Each list needs $Q$ distinct
entries sampled from $[t^{100}]$. Different lists may reuse entries.
\end{lemma}

\begin{proof}
We detail the change from the matrix argument in~\cite{eight}.
Take the least prime $t^{100}<p_*\le 2t^{100}$ and the least positive
generator $\gamma$ modulo $p_*$. Write $c_j,d_j$ for the least
nonnegative residues of $\gamma^{-\binom j2},\gamma^{\binom j2}$
respectively. For $s=2k\lambda+i$, $0\le i<2k$, define
\[
            A_\lambda(i,j)=c_s d_{s+j} c_j,\qquad 0\le j<t .
\]
Block $\lambda$ has $a_0$ rows, each an independent linear combination
of these $2k$ rows with coefficients given by the sampled entries.
The products and sums in this definition are over the integers.

We recall the folded rank estimate~\cite{gk,fg,eight}. For any
real $k$-space $V$,
\begin{equation}\label{eq:fold}
                  \sum_{\lambda<f}\dim A_\lambda V\ge fk-t .
\end{equation}
Modulo $p_*$ the array is $\gamma^{sj}$. Over any extension of the
residue field put a basis in polynomial echelon form with degrees
$e_j<t$. The determinant of the evaluations
$X^{t-e_j}f_j(\gamma^i X)$, $0\le i<k$, has nonzero leading term
by the Vandermonde determinant on $\gamma^{e_j}$ and degree at most
$kt$. The $k$ possible starting points $\gamma^{2k\lambda+i}$,
$0\le i<k$, in each block contribute multiplicity at least
$k-\dim A_\lambda V$ each. Indeed a constant change of columns
produces that many columns vanishing at the point. The points are
distinct. Divide the resulting inequality by $k$. To pass to the
reals use the valuation-ring transfer in Study~008. In a valuation
ring of $\RR$ dominating $\mathbb Z_{(p_*)}$, pivot each vector on
a coordinate dividing all others and split off the normalized pivot.
Reduction of the integral part of a subspace then preserves dimension.
The reduced image contains the image of the reduced space, so the
same lower bound holds before reduction. Requiring the modular argument
over extension fields is essential here.

For a violation choose $k$ independent kernel vectors in the given
row span. Encode the sparse rows with $u$ slots, each specifying one
of $2gt$ locations, padding by zeros. The $u$ entries and $2gk$
combination coefficients are real parameters. The entries of the
$k$ vectors are quadratic polynomials in them. Requiring all checks
to annihilate the vectors gives a homogeneous system in the $Q$
sampled numbers of rank at least $a_0(fk-t)$ by~\eqref{eq:fold}.
Choose at most $v=Q-a_0(fk-t)$ coordinates detecting the kernel.
Add those coordinate equations and use their values as parameters.
There are at most $2^Q$ index sets. The enlarged matrix $M$ has
full column rank at the witness, so solving the normal equations
by determinants expresses all $Q$ numbers as rational functions
with one denominator and degrees at most $4Q$.

For a rational map with common denominator and degrees at most
$D_0$ in $s_0$ variables, at most
$(Q(t^{100}-1)D_0+1)^{s_0}$ grid points can occur off the pole
set. Pull back the grid's Lagrange indicator polynomials and clear
a common denominator. Evaluation at one preimage per attained point
shows linear independence. Count monomials by bounding each exponent
by $Q(t^{100}-1)D_0$. Thus the number of bad tables for a single
list is at most
\[
   (2gt)^u 2^Q
       \big(4Q^2(t^{100}-1)+1\big)^{2gk+u+v}.
\]
By~\eqref{eq:short}, $Q\le2t^2$, $4u\le Q$ and
$2gk+u+v\le2Q/3$. The prefactor is at most $t^Q$ and the
parenthesis at most $t^{105}$. Dividing by $t^{100Q}$ leaves
at most $t^{-29Q}$. Each list reads distinct addresses, so its
marginal distribution is uniform. A union bound over $q$ lists
finishes the proof.
\end{proof}

\subsection{Combining the checks}
Stack group checks and all list checks in $H$. A check on a list
is pulled back by summing coefficients when a position is repeated.
The reported sums fit in $w$ bits if
\begin{equation}\label{eq:width}
                     t(2k)(2t^{100})^4<2^w .
\end{equation}
Use a separate fifteen bits for each group sum. Thus the report length is
\[
                    b=450m/2048+qfa_0w .
\]
The checks, lists and their header are independent of $y$.

\begin{proposition}\label{prop:robust}
Assume the parameters of Lemmas~\ref{lem:groups}, \ref{lem:lists}
and~\ref{lem:local} with $k\le R$ and
\begin{equation}\label{eq:gap}
       64\big(qk(u+1)+R(e+D)5m(2\ell)\big)<qR(u+1).
\end{equation}
With probability at least $1-2\cdot2^{-r}$, $\ker H$ satisfies both
hypotheses of Section~\ref{sec:rank}.
\end{proposition}
\begin{proof}
Distance follows from the groups alone. Suppose the intersection
has dimension at least $R$, and apply Lemma~\ref{lem:lists} to
obtain $W$. Apply the repair lemma to the containing rows. Denote by
$n_j$ their total number of nonzeros after restriction to list $j$,
so $\sum n_j\le(e+D)5m(2\ell)$. For $n_j\le u$, the dimension of
$P_jW$ is less than $k$ by Lemma~\ref{lem:local}. Otherwise use
the bound $R$. In either case
\[
             (u+1)\dim P_jW\le k(u+1)+Rn_j .
\]
Summing contradicts~\eqref{eq:wide} and~\eqref{eq:gap}. We used
only the two stated exceptional events.
\end{proof}

\section{A table with a fixed membership test}\label{sec:table}

Use the same $i,m$ as for $\loc_N$. The following values specify all
the checks and the test. Write
\[
  L_0=28i+5040,\quad v=2^{L_0-200},\quad
  s=2^{\lfloor\lgp L_0\rfloor+1},\quad
  \ell=v/(2^{80}s^2).
\]
Here $L_0<s\le2L_0$ and $2^{80}s^2\le v$, so $\ell$ is a positive
integer. The equality $m=2^{600}v^3$ is the reason for the offset in
$L_0$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Role & Parameters for the table\\
\midrule
Distance and rank & $h=2^{466}v^3,\quad k=v,\quad R=128v,\quad g=\ell R$\\
Lists & $b_0=2^{L_0},\quad q=2b_0,\quad t=2^{412}sv^2$\\
Walk & $p_0=s,\quad D=4096s,\quad e=8192s$\\
Witnesses & $Y=2^{455}v^2,\quad z=2^{460}v^3$\\
Checks & $f=2^{414}sv,\quad a_0=2^{50}\ell,\quad w=4096s$\\
Total sparsity & $u=2^{457}s\ell v^2$\\
Tests & $d=m/8,\quad p=r=2^{360}v^3$\\
\bottomrule
\end{tabular}
\end{center}

We give some details of the slack in these choices. The two
identities $mD/t=b_0$ and $qt=em$ account for both the occupied
and padding slots. We have $YR=2^{462}v^3$, and
$7b_0R^2+r\le z$. The term $64qk(u+1)$ uses exactly half of
the right hand side of~\eqref{eq:gap}. For the rest it suffices to
check $128(e+D)5m(2\ell)<qu$, which follows by direct substitution.
Also $2^s\le t\le 2^{5s}$, so~\eqref{eq:width} holds.
The random table uses $2kfa_0$ entries. From
$2kfa_0=2^{385}v^3/s$ we obtain
$2^r q\le 2^{2r}\le t^{29(2kfa_0)}$, as required.
The remaining local inequalities follow from $fk=4t$,
$fa_0=2^{464}s\ell v$ and the displayed $u$.
Finally $qfa_0w=m/8$, so $b\le m/2$. This gives~\eqref{eq:room},
including $62mp\le dh$. The exact integer checks are in
\texttt{CubeFactory} and \texttt{CubeSpace}.

\subsection{The fields}
At the short lengths without room use just the zero word. Otherwise
the $N$ positions are ordered as follows.
\begin{enumerate}
\item The $m$ primary bits.
\item A header of $2048m$ bits encoding a walk seed and a single
table of $2kfa_0$ entries. All lists use this same table in the
same order. The prime and both chirp sequences are deterministic.
\item The group and list reports for these primary bits and this
header. The sum bits are ordered from least significant to most
significant within a report.
\item A separate instance of $\sat_m$ and zeros to the end of the word.
\end{enumerate}
The header encodes the product of the seed sets by mixed radix,
rejecting indices outside the product. The required capacity follows
from the walk length in Lemma~\ref{lem:lists} and
$100(2kfa_0)\lgp t$ bits before rounding for the random entries.
Indeed $a=L_0<s$ and $368(Da+1)<m$, while
$100(2kfa_0)\lgp t\le500\cdot 2^{385}v^3<m$.
Together with $1840m$ this fits even after rounding.
Neither a rank test nor a search for a good header is part of
membership. The verifier decodes, recomputes the reports, compares
the bits and checks the separate part. The primary check rows for
one header are independent of the word whose sums are reported.

The price experiment pins the sampled header and the actual report.
The separate SAT part can be zero and need not be pinned. Every $y$
therefore has a completion. Equality of the pins forces exactly the
reported check sums. Proposition~\ref{prop:robust} followed by
Proposition~\ref{prop:test} bounds the success rate by $6/2^r$ before
rounding the seed. Since $4096m\le N<2^{96}m$,
\begin{equation}\label{eq:table-final}
 N\le 2^{336}r,\qquad
 N^4\le\big(2^{660}\lfloor\lgp N\rfloor^2\,\ell r\big)^3 .
\end{equation}
For the latter bound substitute $v=2^{80}s^2\ell$ and use
$s\le2\lfloor\lgp N\rfloor$. This proves the table thresholds.

\field{The extension problem} The input is an explicit word in
$\{0,1,*\}^N$. Can its stars be replaced by bits to give a member
of $\tbl_N$? For a three-literal formula with $c_0$ clauses, number
the variables that occur consecutively from one to $n$ and take
\[
 N=4096\cdot2^{15120}+2^{96}\big(n+1024(c_0+1)^2\big).
\]
The chosen $m$ exceeds the parenthesized quantity. The formula fits
in the separate prefix by the encoding estimate below, or the padding
lemma of~\cite{eight}. Prescribe its prefix and its flag one. Any
extension supplies a satisfying assignment. Conversely, pad a satisfying
assignment and choose an arbitrary legal header and the reports of
the zero primary word. This gives an extension. Guessing and checking
a word proves membership in NP. The reduction from three-literal SAT~\cite{ab}
proves hardness. The reduction and the addition bound use different
parts of the word. The latter is not a hardness argument for Boolean
SAT algorithms.

For the time bound in the formal reduction take $n,c_0>0$.
The input gives these two counts in unary and the signed literal
array in mixed radix. A literal has a sign and an index from $0$
to $n-1$, giving radix $2n$. Take the first literal as most
significant and pad the resulting integer to $3c_0(n+1)$ bits,
low bit first. This suffices since $2n\le 2^{n+1}$. These conventions
give a polynomial encoding for consecutively numbered variables.
The output contains all $N$ symbols, with $2$ denoting a star.
In particular, the time bound includes the unprescribed positions.

\section{Putting two tests in the same SAT instance}\label{sec:sat}

Let $\nu(n)=\lceil\lgp(n+1)\rceil$. At length $5L+1$ include the
all-zero word. Every other member has an $L$-bit prefix, a $4L$-bit
assignment and a final one. The prefix starts with two $\nu(L)$-bit
fields giving a skip and a clause count. After skipping the indicated
number of body bits, read exactly that many three-literal clauses.
Each literal is a sign bit followed by a one-based index of width
$\nu(4L)$. A literal is true when the assignment bit differs from
its sign. All numbers in the prefix are most significant bit first.
Reject incomplete fields, a used interval extending past $L$ or an
index outside $1,\ldots,4L$. Repeated literals are legal. Ignore
the prefix suffix and leave unused assignment bits free. In particular
the cost at skip zero for $c_0$ clauses is
\[
    \operatorname{need}(L,c_0)=2\nu(L)+3c_0(1+\nu(4L)).
\]
This is the parser from Study~008, imported unchanged.

\subsection{Addition group}
For a candidate integer $i\ge2^{100}$ put
\[
 a=504i,\qquad n=3^a,\qquad v=4^a,\qquad S=i^8 n^2v .
\]
Choose $m$ largest in Lemma~\ref{lem:groups} with $m\le2^{600}S$.
Then $2^{516}S\le m\le 2^{600}S$. Use the following parameters.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Role & Parameters for the SAT addition group\\
\midrule
Distance and rank & $h=m/2^{134},\quad k=i^4n,\quad R=128k,\quad \ell=n,\quad g=nR$\\
Lists & $b_0=v,\quad q=2v,\quad t=2^{626}i^9n^2$\\
Walk & $p_0=2^{\nu(1024i)},\quad D=4096p_0,\quad e=\lfloor qt/m\rfloor+1$\\
Witnesses & $Y=\lfloor h/(4R)\rfloor,\quad z=h/64$\\
Checks & $f=2^{628}i^5n,\quad a_0=2^{20}n,\quad w=2^{22}i$\\
Total sparsity & $u=2^{641}i^9n^3$\\
Tests & $d=m/8,\quad p=64S,\quad r=64n^3$\\
\bottomrule
\end{tabular}
\end{center}

Here $p$ and $r$ play distinct roles. The circuit allowance uses
$\ell p$, but the random tables must be reliable at the smaller
exponent $r$. To verify the parameters, $b_0R^2=2^{14}S$ and
$n^3\le S$ give the entropy inequality. The bound $mD\le vt$
gives room for the lists. We have $fk=4t$ and
$fa_0 k=2^{648}i^9 n^3=128u$.
As $i\ge2^{100}$, $fa_0\le t$, $256g\le fa_0$, and
$qfa_0w=2^{671}i^6n^2v\le 2^{-45}m$.
The random table budget follows from $q\le 2^r$ and
$2r\le29(2kfa_0)$. For~\eqref{eq:gap}, $R=128k$ again uses half
the available amount in the first term. In the rest use
$(e+D)m\le qt+(1+D)m$ with $mD\le vt$ and $m\le vt$.
Then $128(e+D)5m(2n)<qu$ by the choice of $u$.
The bit bound follows from the displayed powers of $i,3,4$ in
$t,k$ and $w$. The distance and space inequalities of~\eqref{eq:room}
use $h\ge2^{382}S$ and $p\ge r$. These comparisons, including
the roundings, are checked in \texttt{PackedFit}, \texttt{PackedFactory}
and \texttt{PackedSpace}.

\subsection{Computing all reports together}
The number of bits needed to specify the SAT formula is critical.
Encoding one gate for every input of every dot product separately
would lose the exponent. The following two tensor calculations let
us use
\begin{equation}\label{eq:size}
           1+m+C_i\le 4096(2^{700}+200C)^9 i^{180} n v^2
\end{equation}
where $C_i$ is the upper count of clauses for the first group
including its fixed outputs, and $C$ is an absolute integer below.

\field{The folded part} Let $V$ be the transpose of the Vandermonde
matrix on $0,\ldots,511$ and $\mu=(\det V)^2$. Choose $C$ least
with $\mu\le2^C$. Use $W=(2^{22}+200C)i$ bits. Set $d_0=200i$.
The input index $j<t$ and the stacked row index $s<2kf$ each fit
in $d_0$ base-$256$ digits. Indeed $2kf=8t=2^{629}i^9 9^{504i}$
and $504\lgp 9<1598$, leaving more than $2i$ bits to cover
$629+9\lgp i$ for $i\ge 2^{100}$. Compute the $c_j$ scaling first. The
middle matrix has entries $d_{s+j}$. For a single digit pair
$u,v<256$, the vector of products of their evaluations at
$0,\ldots,511$ is the evaluation of the monomial of degree $u+v$.
Multiplying this row on the right by $\det(V)\operatorname{adj}(V)$
recovers its
coefficient vector times $\mu$. Thus the indicator of each digit
sum is a sum of $512$ separated terms, up to this common multiplier.
Tensor over the digits. Use the integer value of the digit sums
in base $256$ as the subscript of the middle sequence. This value
is $s+j$ even when a digit sum exceeds $255$. Extend $d$ by zero
at indices at least $2kf+t$. Such entries can occur when preparing
the diagonal, but never at a required $s+j$. The resulting matrix
uses an input transform, a diagonal of constants and an output
transform. Finish with the $c_s$ scaling. The whole calculation
acquires exactly the common factor $\mu^{d_0}$. This is the integer
interpolation construction of~\cite{eight}.

\field{Mixing across the lists} Put $j_0=504i+40+4\nu(i)$.
Give each of the $q$ lists a distinct $j_0$-element subset $A$
of $[2j_0]$. Indeed $\binom{2j_0}{j_0}\ge4^{j_0}/(2j_0+1)\ge q$,
since $2j_0+1\le1025i$ and $4^{j_0}\ge2^{80}i^8v$.
Encode the $2k$ input indices as ternary strings on $A$ and the
$a_0$ output indices as ternary strings on $A^c$. Both fit since
$\max(2k,a_0)\le3^{j_0}$. For each of the $f$ blocks draw an array
on all ternary strings of length $2j_0$. An entry of the mixing
matrix is addressed by concatenating the two partial strings on
their respective supports. At a fixed list these are distinct
addresses as required in Lemma~\ref{lem:local}.

Here is the contraction implementing all lists in parallel. Adjoin
a blank symbol $*$ to the ternary alphabet. For a symbol $x$ put
$L_i(x)=\1[x=*\ \text{or}\ x=i]$, with $i$ ranging over all four
symbols. For ternary $z$ take the coefficient $-1$ at $i=*$,
one at $i=z$, zero elsewhere. The resulting kernel is
\[
  \sum_i L_i(x)L_i(y)(\1[i=z]-\1[i=*])
   =\1[x\in\{*,z\}]\1[y\in\{*,z\}]-\1[x=y=*].
\]
Within one list each coordinate has precisely one nonblank symbol,
so the tensor product selects the unique ternary address. For
different lists their equal-size supports differ. Somewhere both
symbols are blank and the product vanishes. Summing against the
array gives a single transform of intermediate size $4^{2j_0}$
per block. The diagonal coefficients depend on the sampled header
and can be prepared before the formula is written.

\field{Boolean accounting} All operations on $W$-bit words may run
modulo $2^W$, including negative intermediate coefficients. The final
unscaled list sum $z$ satisfies $0\le z<2^w$ by~\eqref{eq:width}.
Since $V$ is nonsingular and $W=w+Cd_0$, the scaled sum satisfies
$0\le\mu^{d_0}z<\mu^{d_0}2^w\le2^W$. Equality of the computed bits
is therefore equivalent to
equality of the unscaled sums. Group sums use their own fifteen-bit
words.

A Boolean gate of two inputs is enforced by excluding the four
incorrect triples. A constant uses one unit clause. Pad short clauses
by repeating a literal. An adder, including its initial carry, costs
at most $1+40w'$ clauses on $w'$ bits by building the two three-input
functions of each full adder out of binary gates. For each function
compute its two restrictions at the first bit and select between
them with three more gates. This gives $2\cdot5\cdot4=40$ clauses
per bit. Unused clause slots contain tautologies. The following
counts include padding. Write
\begin{align*}
 A(w')&=1+40w',&
 B(w')&=w'+2w'A(w')+A(w'),\\
 T(d',b',w')&=(2d'+1)(b')^{d'}(w'+b' B(w')),&
 G&=30+16384B(15).
\end{align*}
The $B$ term pays for a constant multiplication by successive additions
and one accumulation. The tensor bound $T$ pays for forward and
backward stages and a diagonal. Let $q_G=30m/2048$. The clause count
in~\eqref{eq:size} is
\begin{align*}
 U&=t(W+B(W))+W+T(d_0,512,W)+f(2k)B(W),\\
 C_i&=q_G G+qU+f\big(W+T(2j_0,4,W)\big)+15q_G+fqa_0W .
\end{align*}
The final terms pin the outputs. To see~\eqref{eq:size}, put
$H=(2^{700}+200C)i^{20}$. Then $W,d_0,2j_0,512\le H$,
$512^{200i}\le nv$ and
$4^{2j_0}\le 2^{220}i^{20}v^2$. The two tensor costs above are
at most $H^8nv$ and $H^8v^2$ respectively. Substitute the parameters
and use $n\le v$ to bound $1+m+C_i$ by $4096H^9nv^2$.
The formal construction indexes each clause by its location in the
composed blocks. It never needs an equality test on the Boolean
functions computed by two wires.

\subsection{The choice of indices}
Choose the largest $i\le2L$ with $i\ge2^{100}$ and
\begin{equation}\label{eq:fits}
        m+3C_i\le2L,\qquad 2\operatorname{need}(L,C_i)\le L .
\end{equation}
For $u'<\alpha$ and $z'<\beta$, all sufficiently large $L$ admit
such a choice with
\begin{equation}\label{eq:powers}
                N^{u'}\le n p,\qquad N^{z'}\le n^3 .
\end{equation}
Indeed, choose $\gamma$ strictly between
$\max(0,u'/\log108,z'/\log27)$ and $1/\log48$.
Take a trial $a$ equal to the smallest multiple of $504$ above
$\gamma\log N$. The bound~\eqref{eq:size}, multiplied by the
index widths, is $O(a^{181}48^a)=o(N)$. This gives~\eqref{eq:fits}.
Now $np=64i^8\,108^a$ and $n^3=27^a$. Both increase with $i$,
so the maximal choice works independently of the exponents.

For the other group take the largest $o$ with
\[
     F_L h_o\le L,\qquad
     F_L=2^{180}(\nu(L)+1+\nu(4L)),\qquad h_o=2^{84o+14986}.
\]
It exists eventually. Take $m_0=2^{134}h_o$ positions and just the
group checks, with $p'=r'=h_o/1024$ and $d'=m_0/8$. Thus
$L<2^{84}F_L h_o$ and $r'=\Theta(N/\lgp N)$. Its clause count
$C'_o=(30m_0/2048)(G+15)$ satisfies
$m_0+3C'_o\le 2L$ and $2\operatorname{need}(L,C'_o)\le L$.
These follow from $G\le2^{35}$ and the displayed definition of $F_L$.

\subsection{One price vector}
Put the two groups first in the assignment, followed by the auxiliary
variables. Use the two blocks of clauses and require the output bits
by unit clauses written as repeated literals, with skip zero. The
bounds above pay for all the assignment positions and the one prefix.
Every assignment of the primary bits has a consistent internal
evaluation. Conversely, satisfying the block forces each readout to
be the computed one. This follows by induction from the truth tables,
with disjoint fresh indices for the auxiliary variables of composed
blocks. The output clauses then force equality of both reports.
Consequently pinning the encoded prefix and the flag one exposes
exactly the desired product of fibers in projection. The all-zero
word cannot occur in that face. This argument allows arbitrary
multiplicity of satisfying auxiliary completions. For a fixed
header the wider output fields cost $W$ bits each in the formula,
but their values are functions of the $w$-bit unscaled sums.
Consequently the label count in Section~\ref{sec:finite} still
uses $b=450m/2048+qfa_0w$ for the addition group.

Draw the two raw vectors of~\eqref{eq:draw} independently, using
the chosen header in the addition group. Add the joint pin prices
with magnitude the sum of the two individual values of $D$ from
Section~\ref{sec:finite}. Both hidden words have a simultaneous
completion, which maximizes the score throughout both final jitter
boxes. For the addition analysis freeze the entire second draw.
Its prices are now a fixed offset and the joint pins depend on the
first word only through its report. For the depth analysis freeze the
header and the first draw. Even a header failing the intersection
test gives a correct encoding of its own reports. This proves the
two conditional estimates with the same law, and averaging removes
the conditioning. In particular the depth estimate incurs no loss
from a bad addition header. The two probability exponents can
therefore be different.

\section{Uniform generation and precision}\label{sec:uniform}

We specify the computational interpretation in some detail. An
existence proof for a good check matrix at each length would not
give the sampler of Theorem~\ref{th:main}. The sampler never tries
to decide the universal real-subspace condition of
Proposition~\ref{prop:robust}. It samples without filtering, and the
probability of a bad draw has already been charged.

\subsection{Which choices depend on length?}
The two tables of shifts, the two fixed port identifications and
the local incidence table on a fiber of size $2^{15120}$ are
constants. They may be fixed once by finite search. In particular
one can test all characters, or all subsets of the one fixed fiber,
in this preliminary search. The proof uses the same fixed choices
for all lengths. The resulting asymptotic construction is far beyond
practical implementation.

For the table and local families, scan $i\le N$ for the last fitting
size. For SAT scan $o\le L$ and $i\le2L$. Before computing the inner
index defining $m$ in the addition group, reject a candidate if
\[
                        2^{600}S>2^{84}(2L).
\]
This test cannot reject a feasible candidate by the lower bound on
$m$. It is important to perform it first. The inner scan up to
$2^{600}S$ is now polynomial. Computing powers for any rejected
candidate needs only polynomially many bits, since the exponents in
the preliminary test are linear in the candidate or constant.
Use a fixed default output if there is no feasible index.

For clarity, the following are bounds on the domains of the main
loops. In the table case put $U=N$, and for the SAT addition group
put $U=2^{110}(2L)^2$. In either case
\[
 m\le U,\quad mD\le U^2,\quad 2^a\le U,\quad
 qt\le2U^2,\quad 2kf+t\le2U^2+U
\]
where $a=\lgp b_0$ here. The random coefficient table has at most
$2U^5$ entries. Trial division up to $2U^{100}$ and testing the
distinct powers of candidates below the chosen prime suffice for
the chirp arrays. We use modular exponentiation for those arrays.
The order of a generator is certified by checking that the first
$p_*-1$ powers are distinct. These searches are deterministic.

\field{Walk and list indices} A rotation of the first walk costs at
most $512m$ elementary rotation and wiring steps. A rotation of
the second costs at most $1024(Da+1)^2$. To see these estimates, the
two recurrences for an unpowered round have bounds $10\cdot2^i-9$
and $5\cdot4^j-4$. Squaring calls the preceding rotation twice,
and tensoring the square calls it four times. Include the two small
steps, relabeling and the final fortyfold power. Each wiring splits
or joins polynomial-length vectors, or uses a fixed table. Generate
one trajectory, sort the marked pairs within their label and split
by quotient of rank by $t$. For a label with $u$ marks allocate
$\lfloor u/t\rfloor+1$ chunks, including a possible empty last one.
Rank the pairs of label index and chunk number by the pairing
function of \texttt{OrderBins}. A position's index in its deduplicated
list is the number of smaller positions in that list. A missing
index gets the prescribed padding. All these operations can use
scans of the indicated finite domains.

\field{SAT indices} At a feasible candidate
\[
  2^{2j_0}\le(2L)^4,\qquad 4^{2j_0}\le(2L)^8,\qquad
                   512^{200i}\le(2L)^2 .
\]
Thus we can rank the subsets by enumerating their bit masks and
assign the ternary addresses in order. All transform indices are
polynomial in $L$, including the indices of constants used for
the diagonal. Compute coefficients by products and sums on these
domains, reducing modulo $2^W$ when computing the circuit bits.
The formal block constructors provide a clause function and a
readout function indexed by integers. A parallel composition
selects one block by quotient and remainder. A sequential composition
follows the reference through the later block and then the earlier
one if needed. No satisfying assignment is computed.

For a more explicit bound on reference lookup put
\begin{align*}
 S(w)&=5+w(16+186w),&
 J(b,w)&=5+b(S(w)+13+93w),\\
 L(b,d,w)&=2+d(J(b,w)+6),&
 T_0(b,d,w)&=2L(b,d,w)+S(w)+6 .
\end{align*}
These bound the scaling, linear, layer and tensor searches respectively.
The composition rules add a constant per relabeling and use the
maximum for parallel blocks. Substituting $2j_0\le1024(2L)$,
$d_0\le200(2L)$ and $W\le(2^{22}+200C)2L$ in the two tensor
searches gives the polynomial bound called \texttt{ceiling} in
\texttt{IndexBound}. There are at most $4L$ variable positions and
the clause encoding fits in $L$ bits. This completes the loop bounds
for generating the pinned prefix.

To translate the structural bounds into bit operations, request one
literal at a time, carrying its slot and bit index. In a sequential
block an internal reference needs only an offset. An input reference
from the second block invokes one readout of the first. Thus a lookup
visits at most the sum of the two child bounds plus one. In a batch
it visits just the indicated child. Relabeling changes one index,
padding can return a tautology directly, and a change of proof leaves
the indices unchanged. This induction gives the structural count
above without unfolding a tree of arithmetic values. The output
pins require just one readout per bit. In total there are $O(L)$
queries, each with at most \texttt{ceiling} structural steps.

For these queries store the current block parameters and use the
displayed size formulas for offsets. Integer tuple indices split by
division with remainder. Ranks and their inverses on restricted sets
can use scans of the masks, marks and chunks bounded above. In particular
one never enumerates the set of whole headers. For a diagonal entry
the sum runs over at most $512^{d_0}$ digit vectors or $3^{2j_0}$
ternary vectors, each summand using at most $d_0$ or $2j_0$ fixed
factors and a table lookup. These domains are polynomial by the
preceding bounds. Products can be reduced after every operation.
Thus each structural step has polynomial bit cost.

\subsection{A binary implementation}
The Lean proof gives another way to generate the same indices.
For example, the last $j$ with $2^{84j+15120}\le y$ is
$\lfloor\max(0,\lfloor\lgp y\rfloor-15120)/84\rfloor$,
with zero used for an empty search and for $y=0$. This bypasses
the long inner scan even on rejected candidates. For a transform,
store the clauses and output references for each slice at the
current stage. A step reads the preceding tables at patched indices
and writes the next tables. The bounds on the address spaces above
control both the number of slices and the size of each table.
Induction on the stages identifies each requested literal with the
one in the original block. The polynomial bound for this procedure
is separate from the structural count \texttt{ceiling}.

Here is the cost model. A fixed finite program can scan a bounded
range, update an accumulator and recurse on a decreasing depth.
A recursive node makes four smaller calls, with the work of all
four charged. The first cost bound counts iterations, recursive
calls and arithmetic with charges depending on operand widths.
An integer constant in the program has a fixed binary expansion.
In particular the program has no instruction for obtaining a new
table as a function of the input length.

The simulation uses stacks of bits with an end marker. A control
frame holds a fixed number of stack references. A local step can
inspect, pop or push a bit, or save or restore a reference.
Argument lookup scans the preceding words. Equality tests scan the
two strings up to their first difference or the end. A carry or
borrow pass uses one Boolean cell per bit. Shift and add, long
division and counting bits by successive increments give the bound
$8(a+b+1)^2$ for the arithmetic routines on operands of widths
$a,b$ (charge width one for zero). The binary controller expands
powers into repeated multiplications.

For a polynomial bound $H$ on the register cost, input widths and
input lengths, allow
\[
  128\big(8(2H+1)^2+(H+2)^2+1\big)
\]
ticks per dispatch. Lean proves that the binary execution fits
this allowance in aggregate, including loop tests and the work of
reading and writing. The final execution rules use the actual
scans and arithmetic charges. They receive no $H$ or time limit.
The number of dispatches is at most $8(H+1)$ for the sampler,
after choosing $H$ to cover the request and the entire writer.
Thus one polynomial in $N+B$ works for every possible random tape.

The sampler counts two unary tapes before it requests any coins.
It writes the log prices in increasing coordinate order. Each
integer has a sign bit, a one before each magnitude bit (low bit
first), and a terminating zero. The membership programs receive
a single bit string, in reverse radix order. Every tape of the
specified length encodes exactly one word. For the reduction,
the third tape holds the formula in place of random bits. The
same output convention encodes the three possible symbols.
These are bounds in the stated binary stack model. The fixed
tables make direct execution impractical.

\subsection{Seed and output lengths}
Encode products by concatenation in mixed radix, sums by offset
and a vector by its entries in index order. In each experiment let
$M$ be the cardinality of the entire nonempty raw seed product.
Read $\lfloor\lgp M\rfloor+1$ fair bits as an integer, reduce modulo
$M$, then decode. Each raw seed has at most two preimages. Thus a
probability at most $6/2^r$ becomes at most $12/2^r\le e^{-r/4}$
for $r\ge8$. The reduction is performed once on the entire product.
All conditioning in the earlier arguments concerned the raw law.

For $P=(B+2)(2N+1)$, $v_0=8(P+1)$, define
\[
  D(N,d,P)=(2+v_0)d+(3+v_0)+v_0+405N+4 .
\]
Each group has at most $N$ rows, since every row has at least
one bit in its report and the report fits in the primary length.
In particular $q_H\le2N$ even across both groups. Substituting this
and the entry bound $H_*\le(2^N)^{402}$ in $\rho$ and the pin price
bounds one group's coordinate magnitude by $2^{D(N,d,P)}$.
For $d\le N\le B$ the exponent is at most $1024N^2B$.
Adding two groups costs one further bit in this exponent bound.
The raw sample for each group uses at most
$5N(N+v_0+D(N,N,P))$ bits in the logarithm of its cardinality,
since each of the five arrays has at most $N$ entries with
at most $2^{N+v_0+D(N,N,P)}$ choices per entry. Add $2048N$ for
a table header, or
$368(N^2+1)+1840N+100N^6$ for a SAT header, and one final bit
for the rounding. Ranking and unranking use integer products,
quotients and remainders with these bit bounds. The prices themselves
are generated by the integer sums in~\eqref{eq:draw} and the signed
pin contributions. This gives one polynomial-time procedure on the
two unary parameters for each family.

Combining the rounded rate with~\eqref{eq:table-final},
\eqref{eq:powers}, and the bounds on $r'$ and the local group
proves Theorem~\ref{th:main}. For SAT use $r/4=16n^3$ for the
addition group.

\section{Exact comparisons and their disappearance}\label{sec:lex}

For either family admitting the addition test, fix one header for
which both rank hypotheses hold. Such a header exists by
Proposition~\ref{prop:robust}. For the SAT argument here we may use
just the first group in the prefix. Some report has a fiber of at
least $2^{m-b}\ge 2^{d+g+p}$ words. Pin that report as before.
The words obeying those pins form an exposed face of the finite
set, by using signed unit scores on the pinned positions. Let $E$
be the projection of that face to the primary positions. Each row
of $H$ has a constant score on $E$.

A circuit for $h_F$ with arbitrary real linear gates, constants,
maxima and minima yields a homogeneous comparison network for
$h_E$ with at most as many comparisons. First take the leading
coefficient along rays to remove constants. Next take the directional
derivative at the exposing vector. A strict comparison retains
its winning input and a tie compares derivatives. For the support
function this derivative is the support function of the face.
Restrict the directions to the primary positions. These operations
are the restriction and projection lemmas of~\cite{eight}.

\subsection{Lexicographic readings}
Use a list of directions to evaluate each homogeneous comparison.
For a linear form use the sign of the first nonzero score in the
list, or zero if none exists. A rectifier uses its input exactly
when this sign is positive. Write maxima and minima with one
rectifier and free linear combinations. For any finite collection
of forms the signs can be realized simultaneously at a single real
direction. Induct from the end of the list, adding a sufficiently
large multiple of the first direction to the realizing vector
for the tail. Only finitely many inequalities are required.

The outcomes after a prefix are all finite refinements of that
prefix. Two resulting correction vectors give equal scores on
every direction already read. Indeed assume this for all earlier
corrections. The input difference then has fixed scores on the
prefix. Its first nonzero score fixes the branch, and if all
scores are zero both branches give zero throughout the prefix.
This proves the assertion by induction. Start with the check rows
in a fixed order, obtaining stability in $\ker H$. Next read the
signed axes for $d$ chosen coordinates, using the bits of a word
$y\in E$. Each step is a reading in the sense of Section~\ref{sec:rank}.

There is always a refinement whose output slope is $y$. Append
the full sign vector $2y-\mathbf 1$ to the list and then a basis.
The check rows tie on $E$, the chosen axes weakly favor $y$, and
the sign vector strictly favors $y$ over every other word. The
basis separates distinct slopes. To verify equality of the resulting
linear form and $y$, impose also the two signs of their difference
in the finite realization argument. A strict sign would contradict
exact evaluation at the realizing direction.

If the network had at most $\ell p$ comparisons, the two orders of
counting from Section~\ref{sec:finite}, with $y$ uniform on $E$
and no numerical errors, would give
\[
        1\le 2^{d+g}/|E|+2^p(1-h/(2m))^d\le 2^{1-p}<1 .
\]
This proves the comparison part of Theorem~\ref{th:all}.

\subsection{A statement about intervals}
Call a comparison removed when it stops being live over the set
of possible refinements. A gate which still ties can be removed
under this definition. The experiment concerns the projected
network just described.

\begin{theorem}\label{th:interval}
For $\tbl_N$ one can fix the face, projection and initial check
directions before choosing a network, with $|E|\ge2^{m/2}$.
Fix any homogeneous comparison network for $h_E$ and count its
ordered corrections as in Section~\ref{sec:rank}. Choose $y$ uniformly
from $E$ and, independently, sample $m/8$ positions uniformly with
replacement. Split the signed readings into $w_*=2^{450}v^2$
intervals of $d_*=2^{140}R$ positions each, in the notation of
Section~\ref{sec:table}. Except with probability at most $2/2^{Rw_*}$,
at least half the intervals each remove at least $g$ comparisons
and at least $gw_*/2$ distinct comparisons are removed overall.
\end{theorem}
\begin{proof}
The cardinality follows from $b\le m/2$. Refine the certificate in
Lemma~\ref{lem:debit} by requiring the certified prefix to have at
most $g$ live gates. The same proof works, since a new prefix is
introduced only at exactly $g$ live gates. Thus a state with $a$
live gates has certified budget at least $a-g$.

Starting an interval with $k$ live gates, call it slow if at least
$g$ remain at the end but fewer than $g$ were lost. Put
$b_*=\max(0,k-2g)$. On a slow interval the final budget is at
least $b_*$, and there are at least $g$ live gates throughout.
The same weight calculation as in Lemma~\ref{lem:paths} bounds
its conditional probability by
\[
  2^{\lfloor k/\ell\rfloor-\lfloor b_*/\ell\rfloor}
     (1-h/(2m))^{d_*}
        \le 2^{2R}2^{-6R}=2^{-4R}.
\]
Here $g=\ell R$ and $12mR\le d_* h$. For fixed $y$ and any history
the expectation of $2^{4R}$ raised to the indicator of a slow
interval is at most two. If $Z$ is the number of slow intervals,
iteration gives $\E 2^{4RZ}\le2^{w_*}$. Thus the chance of at
least half slow is at most $2^{-Rw_*}$.

For fixed positions, fewer than $g$ live gates at the end permit
at most $2^{d+g}$ recoverable words. Since
$d+g+Rw_*\le m/2$, the probability of this event is also at most
$2^{-Rw_*}$. Outside the two events, every interval that is not
slow loses at least $g$ gates. Losses are permanent.
\end{proof}

\section{Related work and scope}

Addition counts go back to Schnorr's monotone model~\cite{schnorr}
and to work on exact rational computation such as Kirkpatrick and
Kedem~\cite{kk}. Subtraction-free computation with internal division
has its own algorithms~\cite{fgk}. In particular the logarithmic
transformation and the possibility of efficient signed tropical
computations are established facts~\cite{hkl}. A lower bound in a
model allowing only positive scalar multiplication~\cite{hs} cannot
by itself pay for subtraction after the transformation. Reciprocal inputs~\cite{jss} also differ from arbitrary internal
division.

The distinction is important even for exact support functions.
Black et al.~\cite[Corollary~1.5]{black} give an exponential network
lower bound for almost all matroid base polytopes. We make no claim
to the first existence result for signed comparisons. Here the
families have fixed efficient membership tests, and exact support
is only one conclusion. In another direction, Barez~\cite{barez}
constructs small exact networks for matching. General conversions
from efficient integer evaluation to exact networks or virtual
extended formulations appear in~\cite{blackfive,kkt}. Efficiently
testing membership in a family of words does not supply an algorithm
for optimizing over it. Nor does an exact worst-case lower bound
alone control success on a common distribution of finite inputs.

Our contribution relative to~\cite{eight} is the finite success
bound, the use of erasure repair with a total support budget, and
the way the checks and the depth test fit together. The improvement
of the exponents also uses different list and tensor parameters.
The group construction, the expander products, the folded rank
estimate, formula balancing and radial scaling all have independent
antecedents. We make no priority claim for these techniques in
isolation. A longer comparison is maintained with the proof files.

Three distinctions matter. The depth here counts every binary
operation. The exact support assertion charges comparisons with
real linear operations free. The random-price assertion charges
additions inside the complete positive circuit. It does not grant
an arbitrary extra denominator as a free input. A lower bound
for this circuit model does not resolve P versus NP.

\section*{Proof files and contributions}
The \href{https://github.com/bugduino/astra-papers/tree/29d3107f4cb113134bb0a226e55b8aae6e649c6f/papers/010-finite-prices/lean}{main Lean proofs}
check the integer generators, their agreement with the price laws,
both directions of the SAT projections, the probability bounds
and the resource estimates. The
\href{https://github.com/bugduino/astra-papers/tree/29d3107f4cb113134bb0a226e55b8aae6e649c6f/papers/010-finite-prices/runtime}{running-time proofs}
cover the three samplers, the three membership tests and the
extension reduction in the binary stack model of
Section~\ref{sec:uniform}. The appeal to NP-completeness of
three-literal SAT and the usual guessing argument use standard
complexity theory. Small exact tests illustrate individual steps.

William Bergamo set the research direction, wrote and refined the
prompts, redirected stalled investigations and chose to combine the
addition, depth and finite-price questions. He required a construction
uniform in the length and preservation of the SAT encoding.
OpenAI Astra assisted with the mathematical arguments, formal proofs,
literature review, code and writing. This is a research preprint.
It has not been peer reviewed.

\end{document}